\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage[left=22.5mm,right=22.5mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{graphicx}
\usepackage{tikz}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{observation}[theorem]{Observation}

  {\begin{proof}[#1]}%
  {\end{proof}}

\hypersetup{
  pdfauthor={Zhen Liu},
  pdftitle={Ramsey--Tur\'an densities of cliques in graphs with no large triangle-free sets},
  pdfsubject={Extremal graph theory and sublinear clique independence},
  pdfkeywords={Ramsey--Tur\'an theory, cliques, triangle-free sets, arithmetic progressions}
}

\title{Ramsey--Tur\'an densities of cliques in graphs\\with no large triangle-free sets}
\author{Zhen Liu\thanks{Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian 350003, China.\newline Email: \href{mailto:1552580575@qq.com}{1552580575@qq.com}}}
\date{}

\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\numberwithin{equation}{section}
\newcommand{\RT}{\operatorname{RT}}
\newcommand{\dens}{\varrho_3}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\R}{\mathbb R}
\newcommand{\RR}{\varrho}
\begin{document}
\maketitle

\begin{abstract}
Let $\alpha_3(G)$ be the largest size of a triangle-free vertex set in a graph $G$. Liu, Reiher, \mbox{Sharifzadeh} and Staden showed that the maximum number of edges in an $n$-vertex $K_5$-free graph with $\alpha_3(G)=o(n)$ is $n^2/12+o(n^2)$. Under the same restriction on $\alpha_3$, we construct $K_6$-free graphs attaining the upper bound $n^2/6+o(n^2)$ of Erd\H os, Hajnal, Simonovits, S\'os and \mbox{Szemer\'edi}. More generally, we prove that the maximum for $K_{3t+3}$-free graphs is $\frac{2t-1}{4t+2}n^2+o(n^2)$ for every fixed integer $t\ge1$. Together with earlier results, this determines the asymptotic maximum for every fixed $r\ge4$ when $K_r$ is forbidden.
\end{abstract}

\noindent\textbf{Keywords.} Ramsey--Tur\'an theory, cliques, triangle-free sets, arithmetic progressions.

\noindent\textbf{2020 Mathematics Subject Classification.} Primary 05C35, secondary 05D10.

\section{Introduction}\label{sec:intro}

Tur\'an's theorem~\cite{Turan} gives the maximum number of edges in an $n$-vertex graph containing no copy of the complete graph $K_r$. The extremal graph is complete $(r-1)$-partite, with part sizes differing by at most one. It therefore has an independent set of size at least $n/(r-1)$. For fixed $r\ge3$, Ramsey's theorem~\cite{Ramsey} forces the independence number of every $K_r$-free graph to grow with $n$, but it can grow sublinearly. The effect of this additional restriction on the edge density is a central theme of Ramsey--Tur\'an theory, initiated by S\'os~\cite{Sos} and Erd\H os and S\'os~\cite{ES}.

We impose a stronger restriction. Every set of linearly many vertices must contain a triangle. To make this precise, write $V(G)$ and $E(G)$ for the vertex and edge sets of a graph $G$, put $e(G)=|E(G)|$, and let $G[U]$ be the subgraph induced by $U\subseteq V(G)$. A clique is a set of pairwise adjacent vertices, and an independent set is a set of pairwise nonadjacent vertices. The order of a graph is its number of vertices. For an integer $p\ge2$, the \emph{$p$-independence number} of $G$ is
\[
 \alpha_p(G)=\max\{|U|:U\subseteq V(G),\ G[U]\text{ is }K_p\text{-free}\}.
\]
Thus $\alpha_2$ is the usual independence number. For integers $q>p$, $n\ge1$ and $0\le m\le n$, let $\RT_p(n,K_q,m)$ be the maximum of $e(G)$ over all $n$-vertex $K_q$-free graphs with $\alpha_p(G)\le m$, taking the value zero when this family is empty. Following Liu, Reiher, Sharifzadeh and Staden~\cite{LRSS}, we normalize by the number $\binom n2$ of vertex pairs and write
\begin{equation}\label{eq:density}
 \RR_p(q)=\lim_{\delta\downarrow0}\limsup_{n\to\infty}
 \frac{\RT_p(n,K_q,\lfloor\delta n\rfloor)}{\binom n2}.
\end{equation}
Here $\lfloor x\rfloor$ is the greatest integer at most $x$. The sublinear formulation goes back to Erd\H os, Hajnal, Simonovits, S\'os and Szemer\'edi~\cite[Theorem~2.1]{EHSSS}. For $p=3$, our upper bounds apply to every sequence of $K_q$-free graphs with $\alpha_3(G)=o(n)$. The matching constructions exist at every sufficiently large order, with the required limiting density. In particular, replacing the inner $\limsup$ by $\liminf$ gives the same value. We prescribe no rate of decay for $\alpha_3(G)/n$.

Erd\H os et al.~\cite[Theorem~2.11]{EHSSS} proved that $\dens(5)\le1/6$ and $\dens(6)\le1/3$. Liu et al.~\cite[Corollary~1.2]{LRSS} attained the first bound. We attain the second by constructing a $K_6$-free graph with two equal parts and nearly two thirds of the possible edges between them. This graph is the starting point for the following result.

\begin{theorem}\label{thm:density}
For every integer $t\ge1$,
\[
 \dens(3t+3)=\frac{2t-1}{2t+1}.
\]
\end{theorem}

Since we normalize by $\binom n2$, the coefficients of $n^2$ for $K_6$ and $K_9$ are $1/6$ and $3/10$, respectively. Combining Theorem~\ref{thm:density} with the two previously known residue classes gives the full formula.

\begin{corollary}\label{cor:all}
For every integer $t\ge1$,
\[
 \dens(3t+1)=\frac{t-1}{t},\qquad
 \dens(3t+2)=\frac{5t-4}{5t+1},\qquad
 \dens(3t+3)=\frac{2t-1}{2t+1}.
\]
\end{corollary}
\begin{proof}
The first identity is due to Erd\H os et al.~\cite[Theorem~2.6]{EHSSS}, the second to Liu et al.~\cite[Theorem~1.4]{LRSS}. The third is Theorem~\ref{thm:density}.
\end{proof}

\subsection{From ordinary independence to clique independence}

For ordinary independence the answer depends on the parity of the forbidden clique. In the normalization of~\eqref{eq:density} the classical formulas are
\[
 \RR_2(2s+1)=\frac{s-1}{s}\quad(s\ge1),\qquad
 \RR_2(2s)=\frac{3s-5}{3s-2}\quad(s\ge2).
\]
Erd\H os and S\'os~\cite{ES} settled the odd case. The first difficult even case was $K_4$. Szemer\'edi~\cite{Sz4} proved the upper bound $\RR_2(4)\le1/4$, and Bollob\'as and Erd\H os~\cite{BE} gave a matching construction on a high-dimensional sphere. Erd\H os, Hajnal, S\'os and Szemer\'edi~\cite{EHSS} established the even formula. See Simonovits and S\'os~\cite{Survey} for a survey.

The distinction between the two formulas is visible in the constructions. The \emph{join} of disjoint graphs keeps their internal edges and adds every edge between distinct graphs. For $K_{2s+1}$ one can join $s$ triangle-free graphs of equal order and sublinear independence number. Every clique in the join then has order at most $2s$. For $K_{2s}$ one joins $s-2$ such graphs to a copy of the Bollob\'as--Erd\H os graph, which has two sparse parts with about half the edges between them. In each case increasing the forbidden order by two amounts to adding one more ordinary part and reoptimizing the sizes.

Two other regimes have also been studied. For prescribed sublinear bounds on the independence number, Balogh, Hu and Simonovits~\cite{BHS} investigated phase transitions, and Bennett and Dudek~\cite{BD} obtained bounds for $p$-independence. For a fixed positive independence ratio, Fox, Loh and Zhao~\cite{FLZ} studied $K_4$ near the critical density, and L\"uders and Reiher~\cite{LR} determined the asymptotic density for each forbidden clique when the ratio is sufficiently small.

\subsection{A partition model for clique independence}

A construction of Erd\H os and Rogers~\cite{ER} gives $K_{p+1}$-free graphs with sublinear $p$-independence number. Joining equal copies gives the lower bound in the following result of Erd\H os et al.~\cite[Theorem~2.6]{EHSSS}.
\begin{equation}\label{eq:classical}
 \RR_p(q)\le 1-\frac{p}{q-1},\qquad
 \RR_p(pt+1)=1-\frac1t\quad(t\ge1).
\end{equation}

For disjoint vertex sets $A,B$ let $e_G(A,B)$ count the edges between them. For nonempty $A,B$ their \emph{cross-density} is $d_G(A,B)=e_G(A,B)/(|A||B|)$. The \emph{cross-degree} of a vertex in either part is its number of neighbours in the other part.

For $q=pt+a+1$, where $t\ge1$ and $1\le a\le p$, consider the partition model of Erd\H os et al.~\cite[Section~2]{EHSSS}, with the indexing of Liu et al.~\cite{LRSS}. There are $t+1$ parts $V_0,\ldots,V_t$, each spanning $o(n^2)$ edges. The pair $V_0,V_1$ has cross-density $a/p+o(1)$ and all other pairs have cross-density $1-o(1)$. Optimizing the sizes in this model gives the value
\begin{equation}\label{eq:pred}
 \RR_p^*(pt+a+1)=1-\frac1{\,t-1+2p/(2p-a)\,}.
\end{equation}
Indeed, for a fixed total size of $V_0$ and $V_1$, their contribution is maximized when they are equal. If their combined proportion is $x$ and the other proportions are $x_2,\ldots,x_t$, the limiting proportion of missing edges is
\[
 \left(1-\frac{a}{2p}\right)x^2+\sum_{i=2}^t x_i^2,\qquad
 x+\sum_{i=2}^t x_i=1.
\]
Cauchy--Schwarz gives the minimum $1/(t-1+2p/(2p-a))$, with equality when $x_2=\cdots=x_t=(1-a/(2p))x$ for $t\ge2$. For $t=1$ we have $x=1$.

This model need not be optimal. For example, if $p=2^h$ with $h\ge9$, Liu et al.~\cite[Theorem~1.3]{LRSS} proved that $\RR_p(p+11)=6/p$, whereas $\RR_p^*(p+11)=5/p$. The same authors constructed two-part graphs with cross-density $\ell/p+o(1)$ for $1\le\ell<p$, ruling out $K_{p+\ell+1}$ when $\ell\le p/2$. They also proved matching upper bounds for $\RR_3(3t+2)$ and $\RR_4(4t+2)$. Balogh, Brada\v c and Lidick\'y~\cite{BBL} obtained further bounds by applying the flag algebra method of Razborov~\cite{Raz} to weighted Tur\'an problems. In particular, they determined $\RR_5(12)=10/19$.

\subsection{The case of triangle-free sets}

For $p=3$, Corollary~\ref{cor:all} agrees with~\eqref{eq:pred} for every $q\ge5$. The distinction between $K_5$ and $K_6$ is particularly instructive. Balogh and Lenz~\cite{BL13} proved $\dens(5)>0$, and their product construction in~\cite{BL} gives $\dens(6)\ge1/4$. The construction of Liu et al.~\cite[Theorem~1.1]{LRSS} with $p=3$ and $\ell=1$ yields the optimal density for $K_5$. For $K_6$, the desired cross-density is $2/3$, so $\ell=2$ lies outside the range $\ell\le p/2$ of their clique bound.

The same pair of cross-density $2/3$ occurs in the model for $K_9$, as noted in~\cite[p.~318]{EHSSS}. The table compares Theorem~\ref{thm:density} with earlier bounds. The lower bounds are recorded in~\cite[Section~4]{BBL}. The upper bounds for $K_6$ and $K_9$ are due to Erd\H os et al.~\cite[Theorems~2.11 and~5.4]{EHSSS}. For $K_{12}$ we include the general estimate~\eqref{eq:classical}.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{c|cc|cc}
 $K_r$ & Earlier lower bound & Earlier upper bound & $\RR_3(r)$ & $\RR_3(r)/2$\\
\hline
$K_6$    & $1/4$  & $1/3$  & $1/3$ & $1/6$\\
$K_9$    & $4/7$  & $3/5$  & $3/5$ & $3/10$\\
$K_{12}$ & $7/10$ & $8/11$ & $5/7$ & $5/14$
\end{tabular}
\end{center}

\subsection{The construction and the upper bound}

The following construction gives the lower bound in Theorem~\ref{thm:density} for $t=1$. Taking joins then gives the lower bound for all $t$.

\begin{theorem}\label{thm:block}
For every $\varepsilon>0$ and all sufficiently large $m$, there is a $K_6$-free graph $G$ with a partition $V(G)=X\cup Y$ such that
\begin{enumerate}
\item $|X|=|Y|=m$, and both $G[X]$ and $G[Y]$ are $K_4$-free,
\item $\alpha_3(G)\le\varepsilon m$, and
\item every cross-degree differs from $2m/3$ by at most $\varepsilon m$.
\end{enumerate}
\end{theorem}

A neighbourhood inside either part is triangle-free, so every internal degree is at most $\varepsilon m$. A $K_6$ would have to use two triangles, one in each part, with all nine edges between them. Our construction rules this out by finding a missing edge between any two such triangles.

At cross-density $2/3$, the sector corresponding to edges in the geometric approach of Liu et al.~\cite[Section~6]{LRSS} has angle $4\pi/3$ and is nonconvex. The complementary sector has angle $2\pi/3$ and is closed under addition. We exploit this by making the two parts different. On the first side, ternary words give an exact decomposition of each triangle into a fixed vector and three rotations of a second vector. On the other side, a fine grid on a product of circles gives three approximate rotations with bounded error. These descriptions allow us to choose the endpoints of a missing edge in succession.

Sections~\ref{sec:inputs} and~\ref{sec:construction} give the construction. For the upper bound we use the weighted embedding criterion of Liu et al.~\cite{LRSS}. Section~\ref{sec:reduction} replaces the ordering in that criterion by a minimum over vertex sets and bounds a quadratic maximum in terms of this minimum. Section~\ref{sec:finite} derives the density formula and identifies the equality cases and the smallest positive gap in the finite optimization. Section~\ref{sec:end} treats regularity of the exceptional pair and an application to clique factors.

\paragraph{Notation.}
Graphs are finite, undirected and simple unless orientations or edge multiplicities are specified. An arc $u\to v$ is an edge directed from $u$ to $v$, and $v$ is then an out-neighbour of $u$. Forgetting directions gives the underlying graph. Write $N_G(v)$ for the set of neighbours of $v$, $\deg_G(v)=|N_G(v)|$ for its degree and $\delta(G)$ for the minimum degree. We omit the subscript when the graph is clear. For a positive integer $d$ write $[d]=\{1,\ldots,d\}$. For real $x$ put $x_+=\max\{x,0\}$. We write $u=o(v)$ if $u/v\to0$ and $u=O(v)$ if $|u/v|$ stays bounded. A subscript on $O$ indicates a parameter on which the bound may depend. The variable tending to infinity is the graph order unless another variable is indicated. All forbidden clique orders are fixed.

\section{Two ways to find a triangle}\label{sec:inputs}

Write $\C$, $\R$ and $\mathbb Z$ for the complex numbers, the real numbers and the integers, respectively. In $\C^d$ use the Euclidean norm $\norm z=(\sum_{i=1}^d |z_i|^2)^{1/2}$. For a nonempty set $A$ in a Euclidean space let $\dist(z,A)=\inf_{a\in A}\norm{z-a}$. Put $\omega=\exp(2\pi\mathrm i/3)$, where $\mathrm i^2=-1$. Thus $\omega^3=1$ and $1+\omega+\omega^2=0$. For a positive integer $N$, write
\[
 \mu_N=\{\exp(2\pi\mathrm i j/N):0\le j<N,\ j\in\mathbb Z\}.
\]
The two vertex sets in our construction are disjoint copies of $\mu_3^d$ and $\mu_{3d}^d$. Each vector has norm $\sqrt d$. We shall orient the internal edges so that an arc $u\to v$ means that $v$ is close to $\omega u$. A directed triangle consists of distinct vertices $v_0,v_1,v_2$ with arcs $v_0\to v_1\to v_2\to v_0$. We need such a triangle in every subset of fixed positive density on either side.

\subsection{Progressions that change almost every coordinate}
Let $\F_3=\mathbb Z/3\mathbb Z$, the field of integers modulo three. Coordinates of a word in $\F_3^d$ are indexed by $[d]$. For $h\in\F_3^d$ write $|h|=|\{s:h_s\ne0\}|$ for the number of nonzero coordinates of $h$. The density of $A\subseteq\F_3^d$ is $|A|/3^d$. Write $\Prb$, $\E$ and $\Var$ for probability, expectation and variance.

The density Hales--Jewett theorem~\cite{FK,Polymath} gives a combinatorial line in a dense set of sufficiently long ternary words. Such a line is obtained by fixing some coordinates and filling all remaining coordinates, a nonempty set, successively with $0,1,2$. Here we allow different starting symbols in the changing coordinates and require almost all coordinates to change.

Call a difference $h$ \emph{binary} if $h\in\{0,1\}^d$. Shahab~\cite{Shahab} proved that a set of density at least $\eta>0$ contains at least $c(\eta)6^d$ ordered progressions $u,u+h,u+2h$ with nonzero binary difference, for some $c(\eta)>0$ and all sufficiently large $d$. See also~\cite[Corollary~1.2]{Costa}. A uniformly random binary difference changes about half of the coordinates. To change nearly all of them we bias its distribution. The following uniform-marginal case of Costa's theorem on same-set hitting allows this choice of bias. For background on same-set hitting, see H\k{a}z\l a, Holenstein and Mossel~\cite{HHM}.

\begin{theorem}[Costa {\cite[Theorem~1.1]{Costa}}, uniform marginal case]\label{thm:hit}
Let $\Omega$ be a finite nonempty set and $\nu$ a probability law on $\Omega^3$. Suppose that each entry is uniform on $\Omega$ and that $\nu(a,a,a)>0$ for every $a\in\Omega$. For every $0<\eta<1$ there is a constant $c=c(\nu,\eta)>0$ with the following property. Form a three-row array by sampling $d\ge1$ independent columns with law $\nu$. For every $A\subseteq\Omega^d$ with $|A|\ge\eta|\Omega|^d$, the probability that all three rows belong to $A$ is at least $c$.
\end{theorem}

\begin{lemma}\label{lem:words}
For all $\eta,\rho\in(0,1)$ and all sufficiently large $d$, every $A\subseteq\F_3^d$ of density at least $\eta$ contains a progression
\[
 u,\quad u+h,\quad u+2h,\qquad h\in\{0,1\}^d,\quad |h|\ge(1-\rho)d.
\]
\end{lemma}

\begin{proof}
Take $U$ uniform on $\F_3$ and, independently, take $D\in\{0,1\}$ with $\Prb(D=0)=\rho/2$ and $\Prb(D=1)=1-\rho/2$. Use the column
\[
 (U,U+D,U+2D).
\]
Conditional on either value of $D$, each entry is uniform on $\F_3$. Every diagonal triple has probability $\rho/6>0$. Thus Theorem~\ref{thm:hit} gives a lower bound $c>0$, independent of $d$, for the probability that the three rows $u,u+h,u+2h$ all lie in $A$. Here $h$ consists of the $d$ sampled steps. The number of zero steps is binomial with mean $\rho d/2$, so the probability of more than $\rho d$ zero steps tends to zero. Once that probability is less than $c$, the two requirements hold simultaneously with positive probability.
\end{proof}

\subsection{Approximating three rotations on a finite grid}

On the ternary side the error in approximating a rotation can grow like $\sqrt{\rho d}$. On the other side we need an error bounded independently of $d$. We obtain it by rounding points from the continuous torus to a finer grid.

\begin{lemma}\label{lem:grid}
For every $0<\eta<1$ there is $L=L(\eta)$ such that, for all sufficiently large $d$, every $A\subseteq\mu_{3d}^d$ of size at least $\eta(3d)^d$ contains distinct $y_0,y_1,y_2$ satisfying
\[
 \norm{y_{j+1}-\omega y_j}\le L\qquad (j\in\mathbb Z/3\mathbb Z).
\]
\end{lemma}
\begin{proof}
Let $\theta=(\theta_1,\ldots,\theta_d)$ have independent uniform coordinates in $[0,2\pi)$. Put
\[
 z(\theta)=(e^{\mathrm i\theta_1},\ldots,e^{\mathrm i\theta_d}),\qquad
 D(\theta)=\dist(z(\theta),A).
\]
Rounding each coordinate of $z(\theta)$ to the nearest element of $\mu_{3d}$ gives a uniform point of $\mu_{3d}^d$, since the arcs used for rounding have equal length. Ties have probability zero. Each coordinate moves by at most $\pi/(3d)$, so the whole vector moves by at most $\pi/(3\sqrt d)\le1$ for $d\ge2$. Thus $\Prb(D\le1)\ge\eta$.

We use the classical Poincar\'e inequality on the flat torus, that is, the space of angles modulo $2\pi$ in each coordinate~\cite[Section~1.1]{Stein}. In the present normalization it gives
\[
 \Var(g(\theta))\le\E\norm{\nabla g(\theta)}^2
\]
for any smooth real function $g$ of period $2\pi$ in each coordinate, where $\nabla g$ denotes its gradient. Since $|e^{\mathrm i s}-e^{\mathrm i t}|\le|s-t|$, the triangle inequality gives $|D(\theta)-D(\phi)|\le\norm{\theta-\phi}$ for all angle vectors $\theta,\phi$. In other words, $D$ is $1$-Lipschitz. Thus $\Var D\le1$. Indeed, averaging translates of $D$ against a smooth probability density supported in a ball of radius $\delta$ gives a smooth periodic function of Lipschitz constant at most one, hence with gradient of norm at most one. It differs uniformly from $D$ by at most $\delta$, so the variance bound passes to the limit.

If $\E D>1$, the event $D\le1$ contributes at least $\eta(\E D-1)^2$ to the variance. In all cases $\E D\le1+\eta^{-1/2}$. Put $R=4(1+\eta^{-1/2})$. Markov's inequality gives $\Prb(D>R)\le1/4$. Since $\omega^j z(\theta)$ has the same distribution as $z(\theta)$, the union bound gives a point $z$ with
\[
 \dist(\omega^j z,A)\le R\qquad(j=0,1,2).
\]
Choose $y_j\in A$ within distance $R$ of $\omega^jz$. The three centres have pairwise distance $\sqrt{3d}>2R$ for large $d$, so these points are distinct. The triangle inequality gives the conclusion with $L=2R$.
\end{proof}

\section{The construction}\label{sec:construction}

We first construct a graph with parts $X_0=\mu_3^d$ and $Y_0=\mu_{3d}^d$, using disjoint copies even when two vectors coincide. These parts have different sizes. Once the parameters are fixed, replacing each vertex by a suitable number of copies will give both parts the prescribed size.

\subsection{The internal graphs}
Fix $\varepsilon>0$. Choose $0<\eta<\min\{1/10,\varepsilon/5\}$ and let $L$ be given by Lemma~\ref{lem:grid}. Choose $\tau$ and then $\rho$ so that
\begin{equation}\label{eq:params}
 0<\tau<\eta/12,\qquad 0<\rho<1/9,\qquad L\sqrt\rho<\tau .
\end{equation}
Take $d$ sufficiently large for Lemmas~\ref{lem:words} and~\ref{lem:grid} with these parameters, for $3L<\sqrt{3d}$ and for the degree estimate in Section~\ref{sec:degrees} below.

We use the following observation twice. Suppose that a directed graph has its vertices represented by vectors of norm $\sqrt d$ in $\C^d$ (we use the same letter for a vertex and its vector) and that every arc $u\to v$ satisfies $\norm{v-\omega u}\le R$, where $3R<\sqrt{3d}$. A loop would imply $\norm{u-\omega u}\le R$, and two opposite arcs would give $\norm{u-\omega^2u}\le2R$. Both norms equal $\sqrt{3d}$. Moreover, arcs $u\to v$, $v\to w$ and $u\to w$ would give
\[
 \sqrt{3d}=\norm{\omega^2u-\omega u}
 \le\norm{\omega^2u-\omega v}+\norm{\omega v-w}+\norm{w-\omega u}
 \le3R.
\]
Thus there is no transitive triangle, that is, a triangle oriented as $u\to v$, $v\to w$, $u\to w$. The only other orientation of a triangle, up to relabelling, is a directed cycle. In any orientation of $K_4$ some vertex has at least two out-neighbours, which give a transitive triangle with that vertex. The underlying graph is therefore $K_4$-free.

\smallskip
\noindent\emph{The ternary part $X_0$.}
Put $x\to x'$ if
\[
 x'_s/x_s\in\{1,\omega\}\quad(s\in[d]),\qquad
 |\{s:x'_s=x_s\}|\le\rho d.
\]
Each unchanged coordinate contributes $|1-\omega|^2=3$ to $\norm{x'-\omega x}^2$, and every other coordinate contributes zero. Thus we may take $R=\sqrt{3\rho d}$, which satisfies $3R<\sqrt{3d}$ by~\eqref{eq:params}. Identify $x_s=\omega^{u_s}$ with $u_s\in\F_3$. Given a set of at least $\eta|X_0|$ vertices, apply Lemma~\ref{lem:words} to its exponent vectors to obtain a progression with difference $h$. In each coordinate the exponents either stay fixed or increase by one modulo three at every step, including the return to the first word. The three words are distinct since $|h|\ge(1-\rho)d>0$. They give a directed triangle in the set.

Consider \emph{any} triangle $x_0\to x_1\to x_2\to x_0$. In each coordinate the product of the three successive multipliers is one. Thus they are either all $1$ or all $\omega$. At most $\rho d$ coordinates are constant, by the rule for any one arc. Keeping the constant coordinates of $x_0$ in $c$ and its remaining coordinates in $a$, with zeroes elsewhere, gives
\begin{equation}\label{eq:x}
 x_i=c+\omega^i a\quad (i=0,1,2),\qquad \norm c\le\sqrt{\rho d}.
\end{equation}

\smallskip
\noindent\emph{The grid part $Y_0$.}
Put $y\to y'$ if $\norm{y'-\omega y}\le L$. The same observation applies, and Lemma~\ref{lem:grid} gives a triangle in every subset of size at least $\eta|Y_0|$. For a triangle $y_0\to y_1\to y_2\to y_0$, write $y=y_0$. Since $\norm{y_0-\omega y_2}=\norm{y_2-\omega^2y_0}$, the first and last arcs give
\begin{equation}\label{eq:y}
 y_j=\omega^j y+e_j\quad(j=0,1,2),\qquad e_0=0,\quad \norm{e_j}\le L.
\end{equation}
In~\eqref{eq:x} the vector $c$ is common to all three vertices. In~\eqref{eq:y} the errors can vary with $j$ but have bounded norm. We will use both properties in choosing a missing edge. We now forget the orientations. For any choice of the cross-edges, a triangle-free set meets each part in less than an $\eta$ fraction of its vertices.

\subsection{Choosing a missing edge}
Let $Q$ be the closed sector in the complex plane given by
\[
 Q=\{s+\mathrm i t:s\ge0,\ |t|\le\sqrt3\,s\}.
\]
Two properties of $Q$ will be used. Its three rotations $Q,\omega Q,\omega^2Q$ cover $\C$, since each has angle $2\pi/3$. Hence one of $z,\omega z,\omega^2z$ belongs to $Q$ for every $z\in\C$. Also $Q$ is closed under addition by its defining inequalities. Define the complex \emph{bilinear} form
\[
 B(x,y)=\frac1{\sqrt d}\sum_{s=1}^d x_s y_s .
\]
We join $x\in X_0$ and $y\in Y_0$ precisely when
\begin{equation}\label{eq:cross}
                 \dist(B(x,y),Q)>\tau .
\end{equation}

\begin{figure}[!ht]
\centering
\resizebox{.94\linewidth}{!}{%
\begin{tikzpicture}[x=1bp,y=1bp,line cap=round,line join=round,>=latex]
  \definecolor{coneink}{HTML}{101922}
  \definecolor{coneteal}{HTML}{11625F}
  \definecolor{conegrey}{HTML}{62707A}
  \definecolor{conefill}{HTML}{E3F1F0}
  \useasboundingbox (0,0) rectangle (405,163);
  \begin{scope}[shift={(91,81)}]
    \fill[conefill] (0,0) -- (-60:71bp) arc (-60:60:71bp) -- cycle;
    \draw[conegrey,line width=.65bp] (0,0) circle (71bp);
    \draw[conegrey,line width=.85bp] (0,0) -- (-71,0);
    \draw[coneteal,line width=.85bp] (-60:71bp) -- (0,0) -- (60:71bp);
    \draw[coneteal,line width=.65bp] (-60:16bp) arc (-60:60:16bp);
    \fill[coneink] (0,0) circle (1.55bp);
    \node[coneteal,font=\large] at (37,0) {$Q$};
    \node[coneink] at (-25,36) {$\omega Q$};
    \node[coneink] at (-25,-36) {$\omega^2 Q$};
  \end{scope}
  \begin{scope}[shift={(235,81)}]
    \fill[conefill] (0,0) -- (42,72.746) -- (144,72.746)
      -- (144,-72.746) -- (42,-72.746) -- cycle;
    \draw[coneteal,line width=.85bp] (42,-72.746) -- (0,0) -- (42,72.746);
    \node[coneteal,font=\large] at (124,-55) {$Q$};
    \coordinate (O) at (0,0);
    \coordinate (U) at (50,-19);
    \coordinate (V) at (40,44);
    \coordinate (S) at (90,25);
    \draw[fill=white,draw=coneteal,line width=.9bp] (S) circle (19bp);
    \draw[conegrey,line width=.9bp,dash pattern=on 3bp off 2bp] (V) -- (S) -- (U);
    \draw[->,coneink,line width=1.2bp] (O) -- (U);
    \draw[->,coneink,line width=1.2bp] (O) -- (V);
    \draw[->,coneteal,line width=1.2bp] (O) -- (S);
    \draw[coneteal,line width=.7bp] (S) -- ++(60:19bp);
    \fill[coneink] (O) circle (1.55bp);
    \fill[coneteal] (S) circle (1.35bp);
    \node[coneink,left] at (O) {$0$};
    \node[coneink,below] at (U) {$u$};
    \node[coneink,above] at (V) {$v$};
    \node[coneteal,right] at (109,25) {$u+v$};
    \node[coneteal] at (102,31) {$\tau$};
  \end{scope}
\end{tikzpicture}%
}
\caption{The three rotations of the closed sector cover the plane. On the right, the two chosen summands $u,v$ lie in $Q$. The disk of radius $\tau$ about their sum consists entirely of values that certify a missing edge.}\label{fig:cone}
\end{figure}

Since both parts are $K_4$-free, a $K_6$ would consist of two triangles with all nine cross-edges present. Take arbitrary triangles in $X_0$ and $Y_0$, labelled as in~\eqref{eq:x} and~\eqref{eq:y}. First choose $j\in\{0,1,2\}$ such that $u=\omega^j B(c,y)$ lies in $Q$. This fixes the actual vertex $y_j$, including its error $e_j$. Next choose $i\in\{0,1,2\}$ such that $v=\omega^iB(a,y_j)$ lies in $Q$. Both choices are possible by the covering property, even when a summand is zero. Bilinearity gives
\begin{equation}\label{eq:key}
 B(x_i,y_j)=\underbrace{\omega^j B(c,y)+\omega^i B(a,y_j)}_{\displaystyle u+v\in Q}
                +B(c,e_j).
\end{equation}
By Cauchy--Schwarz and~\eqref{eq:params},
\[
 |B(c,e_j)|\le\frac{\norm c\,\norm{e_j}}{\sqrt d}
 \le L\sqrt\rho<\tau.
\]
Hence $x_iy_j$ is missing by~\eqref{eq:cross}. Figure~\ref{fig:cone} illustrates the two rotations. The order of the choices in~\eqref{eq:key} is important. Expanding both summands at the outset would introduce $B(a,e_j)$, for which the available bound is $L$. By choosing $i$ after $j$ we include this term in the rotation of $B(a,y_j)$.

\subsection{A single estimate for all cross-degrees}\label{sec:degrees}

Fix a vertex in either part and choose a vertex uniformly from the other part. In both cases the value of the form in~\eqref{eq:cross} has the distribution of
\[
 Z=\frac1{\sqrt d}\sum_{s=1}^d b_s U_s ,
\]
where the $b_s$ are fixed complex numbers of modulus one and the $U_s$ are independent and uniform on $\mu_N$. Here $N=3d$ if we fixed a vertex of $X_0$ and $N=3$ if we fixed a vertex of $Y_0$.

Since $3$ divides $N$, the law of $Z$ is invariant under multiplication by $\omega$. For $z\in\C$ let
\[
 M(z)=\bigl|\{j\in\{0,1,2\}:\dist(\omega^j z,Q)>\tau\}\bigr|.
\]
The covering property gives $M(z)\le2$ for every $z$, including $z=0$. Let $S$ be the union of the closed strips of radius $\tau$ about the three lines containing the boundary rays of $Q,\omega Q,\omega^2 Q$. Rotation by $\omega$ permutes the lines and preserves $S$. If $z\notin S$, exactly one of its three rotations lies in $Q$. The other two are outside $Q$ and are farther than $\tau$ from both boundary rays, so $M(z)=2$. Consequently
\[
 \frac23\bigl(1-\Prb(Z\in S)\bigr)
 \le \frac{\E M(Z)}3
 =\Prb\bigl(\dist(Z,Q)>\tau\bigr)\le\frac23 .
\]

For the line with unit normal $e^{\mathrm i\theta}$, set $T_s=\operatorname{Re}(e^{-\mathrm i\theta}b_sU_s)$. Here $\operatorname{Re}$ denotes real part. As $\E U_s=\E U_s^2=0$ by summing roots of unity,
\[
 \E T_s=0,\qquad \E T_s^2=1/2,\qquad |T_s|\le1.
\]
For the second identity use $(\operatorname{Re}w)^2=(|w|^2+\operatorname{Re}(w^2))/2$. By the Berry--Esseen inequality for independent summands~\cite[Theorem~0.1]{Vershynin}, the distribution function of $\sqrt{2/d}\sum_s T_s$ differs from that of a standard normal variable by at most
\[
 C\sum_{s=1}^d\E\left|\sqrt{2/d}\,T_s\right|^3\le \frac{2^{3/2}C}{\sqrt d}
\]
at every real argument, with an absolute constant $C$. Independence and the factor $\sqrt{2/d}$ give variance one, as required. Since the standard normal density is bounded by $1/\sqrt{2\pi}$, applying the estimate at the endpoints of $[-\sqrt2\tau,\sqrt2\tau]$ gives
\[
 \Prb\bigl(|\operatorname{Re}(e^{-\mathrm i\theta}Z)|\le\tau\bigr)
 \le 2\tau/\sqrt{\pi}+O(d^{-1/2}).
\]
At the lower endpoint we take the left limit to include any atom. This estimate is uniform in $\theta$ and in the fixed vertex.

By the union bound, $\Prb(Z\in S)\le6\tau/\sqrt{\pi}+O(d^{-1/2})<\eta$ for large $d$. Hence
\begin{equation}\label{eq:degree}
 \frac23-\eta\ \le\ \Prb\bigl(\dist(Z,Q)>\tau\bigr)\ \le\ \frac23.
\end{equation}
This probability is exactly the cross-degree of the fixed vertex divided by the size of the opposite part.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:block}]
Fix $d$ and take $m$ so large that both parts have size at most $\eta m$. For each part of size $N$, write $m=bN+s$ with $0\le s<N$. Replace $s$ vertices by $b+1$ copies each and the rest by $b$ copies each. Join two copies precisely when their originals are adjacent. Write $G$ for the resulting graph and $X,Y$ for its two parts. Copies of the same vertex are nonadjacent, so every clique projects injectively to a clique. This preserves all clique restrictions.

The projection of a triangle-free set is triangle-free, since a triangle in the projection lifts by choosing one representative of each of its vertices in the set. In a part of original size $N$ the set therefore contains fewer than $\eta N(m/N+1)\le2\eta m$ copies. Thus $\alpha_3(G)<4\eta m$. If an original vertex had $D$ neighbours in the opposite part of size $N$, the cross-degree $D'$ of any copy satisfies $|D'-mD/N|\le D\le N$. By~\eqref{eq:degree},
\[
 |D'-2m/3|\le N+m|D/N-2/3|\le2\eta m.
\]
Both bounds are smaller than $\varepsilon m$.
\end{proof}

\subsection{The lower bound for all multiples of three}\label{sec:join}

Fix $t\ge1$. Take the join of a graph from Theorem~\ref{thm:block} and $t-1$ graphs from the Erd\H os--Rogers theorem~\cite{ER}. This is the partition model of Section~\ref{sec:intro} with $p=3$ and $a=2$. The two parts of the first graph have size $3n/(4t+2)+O(1)$ each. Each remaining part has size $4n/(4t+2)+O(1)$ and induces a $K_4$-free graph with sublinear $3$-independence number.

Round the $t+1$ sizes to sum to $n$, taking the first two sizes to differ by at most one. If the first graph needs odd order, construct it with one additional vertex and delete that vertex from one side. This changes each remaining degree by at most one. To let the error tend to zero, choose strictly increasing integers $n_i$ such that Theorem~\ref{thm:block} applies with $\varepsilon=1/i$ to the required part sizes for all $n\ge n_i$. Use this value of $\varepsilon$ when $n_i\le n<n_{i+1}$.

A clique uses at most $5+3(t-1)=3t+2$ vertices. A triangle-free set meets each of the fixed number of summands in $o(n)$ vertices. A vertex in any of the last $t-1$ parts is adjacent to every vertex outside its own part. A vertex in one of the first two parts can miss its own part and at most a $(1/3+o(1))$ fraction of the other. In both cases the number of vertices outside its neighbourhood, including itself, is at most
\[
 \left(\frac{3+3/3}{4t+2}+o(1)\right)n
 =\left(\frac4{4t+2}+o(1)\right)n.
\]
Consequently $\delta(G)\ge((2t-1)/(2t+1)-o(1))n$. Summing the degrees proves the lower bound in Theorem~\ref{thm:density}.

For $K_9$ the three limiting proportions are $3/10,3/10,4/10$. The internal graphs have $o(n^2)$ edges, since each internal neighbourhood in a $K_4$-free graph is triangle-free. The coefficient of $n^2$ is thus
\[
 \frac23\left(\frac3{10}\right)^2+2\cdot\frac3{10}\cdot\frac4{10}=\frac3{10}.
\]

\section{From weighted graphs to a linear bound}\label{sec:reduction}

\subsection{The weighted embedding criterion}

We use the reduction of Liu et al.~\cite{LRSS}, which incorporates Szemer\'edi's regularity lemma~\cite{Sz} and the clique embedding step. We give the precise form for $p=3$.

A \emph{$3$-weighted graph} on $[N]$ assigns an integer $W_{ij}=W_{ji}\in\{0,1,2,3\}$ to each pair of distinct vertices. Set $W_{ii}=0$. Its minimum weighted degree is $\min_i\sum_j W_{ij}$. Call a nonempty set $I\subseteq[N]$ \emph{positive} if $W_{ij}>0$ for all distinct $i,j\in I$. 

For a fixed ordering of $I$, assign a label to each vertex according to the weights of its edges to earlier vertices. The label is $3$ if all these weights are three, which includes the case of the first vertex. It is $2$ if exactly one weight is two and all the others are three. In every other case it is $1$.

In the terminology of~\cite[Section~5.4]{LRSS}, these are the labels of the maximal dominating extension for this ordering. Its size is the sum of the labels. Denote the largest such sum over all orderings of $I$ by $B_W(I)$.

\begin{theorem}[Liu et al. {\cite[Definition~5.4 and Lemma~5.8]{LRSS}}]\label{thm:weighted}
Let $r\ge4$ and $0\le D<1$. Suppose that for every $N\ge1$, each $3$-weighted graph on $[N]$ with minimum weighted degree greater than $3DN$ contains a positive set $I$ with $B_W(I)\ge r$. Then $\dens(r)\le D$.
\end{theorem}

\subsection{Replacing the ordering by a deletion problem}

Let $H$ be a finite loopless multigraph on $k$ vertices. Write $m_{ij}=m_{ji}\in\{0,1,2\}$ for the number of edges between distinct vertices $i,j$, and put $m_{ii}=0$. All degrees and edge counts in a multigraph include multiplicity. For $U\subseteq V(H)$ let $H-U$ be the graph induced by $V(H)\setminus U$, and write $H-v$ for the deletion of one vertex $v$. Define
\begin{equation}\label{eq:b}
 s(H)=\min_{U\subseteq V(H)}\bigl(2|U|+e(H-U)\bigr),
 \qquad b(H)=3k-s(H).
\end{equation}
Thus $s(H)$ charges two units for each deleted vertex and one for each surviving edge. Taking $U=V(H)$ shows that $s(H)\le2k$ and hence $b(H)\ge k$. For a positive set $I$ in a $3$-weighted graph $W$, form a multigraph $H_I$ on $I$ by setting $m_{ij}=3-W_{ij}$ for $i\ne j$. The missing weight of a pair is now its edge multiplicity.

\begin{lemma}\label{lem:order}
For every positive set $I$ we have $B_W(I)=b(H_I)$.
\end{lemma}
\begin{proof}
Write $H=H_I$. For an ordering $\pi$ let $d_\pi^-(i)$ count the edges of $H$ from $i$ to its predecessors, with multiplicity. An edge of weight two contributes one to $d_\pi^-(i)$, and an edge of weight one contributes two. Hence the label at $i$ is $3-\min\{2,d_\pi^-(i)\}$. Thus it suffices to show
\[
 \min_\pi\sum_{i\in I}\min\{2,d_\pi^-(i)\}=s(H).
\]
For any $U\subseteq I$, list the vertices of $I\setminus U$ first. Their contribution is at most $e(H-U)$ and the rest contribute at most $2|U|$. This proves that the minimum over orders is at most $s(H)$.

Conversely, for any order $\pi$ put $U=\{i:d_\pi^-(i)\ge2\}$. These vertices contribute exactly $2|U|$. At every other vertex the summand is $d_\pi^-(i)$, so every edge of $H-U$ is counted at its later endpoint. Thus this order costs at least $2|U|+e(H-U)\ge s(H)$.
\end{proof}

\subsection{A quadratic maximum}

Let $M_H=(m_{ij})$ be the adjacency matrix of $H$, let $I_k$ be the $k$-by-$k$ identity matrix, and put $A_H=I_k+M_H/3$. With $\one$ the all-ones column vector of the required size and $\top$ denoting transpose, define
\begin{equation}\label{eq:C}
 \Phi_H(z)=2\one^{\top}z-z^{\top}A_Hz,\qquad
 C(H)=\max_{z\in[0,\infty)^k}\Phi_H(z).
\end{equation}
Here and below, $\norm z$ on a real vector space denotes the Euclidean norm. A maximum exists. Indeed, $\Phi_H$ is continuous and is bounded above by $\sum_i(2z_i-z_i^2)$, which tends to $-\infty$ as $\norm z\to\infty$. For $k=0$ put $C(H)=0$.

For $k\ge1$ label the vertices arbitrarily by $[k]$, and assign the weight $w_{ij}=1-m_{ij}/3$ to each pair $i\ne j$. For a probability vector $x$ (that is, $x_i\ge0$ and $\sum_i x_i=1$), set
\[
 F(x)=2\sum_{i<j}w_{ij}x_ix_j.
\]
Then $1-F(x)=x^{\top}A_Hx\ge\sum_i x_i^2>0$. Every nonnegative vector lies on some ray $z=\lambda x$, $\lambda\ge0$, and the maximum of $2\lambda-\lambda^2(1-F(x))$ on this ray is $1/(1-F(x))$. Thus
\begin{equation}\label{eq:ray}
 C(H)=\frac1{1-\max_x F(x)} .
\end{equation}

\begin{lemma}\label{lem:transfer}
Fix an integer $r\ge4$ and a real number $T\ge1$. If every multigraph $H$ as above with $b(H)\le r-1$ satisfies $C(H)\le T$, then $\dens(r)\le1-1/T$.
\end{lemma}
\begin{proof}
Put $D=1-1/T$ and take a $3$-weighted graph as in Theorem~\ref{thm:weighted} with minimum weighted degree greater than $3DN$. For probability vectors $x$ on $[N]$ set
\[
 F_W(x)=\frac13\sum_{i,j} W_{ij}x_ix_j.
\]
At the uniform vector this is $\sum_{i,j}W_{ij}/(3N^2)>D$. By compactness there is a maximizer, and we take one with the smallest possible support $I=\{i:x_i>0\}$. The standard argument of Motzkin and Straus~\cite{MS} shows that $I$ is positive. Indeed, if $W_{ij}=0$ for distinct $i,j\in I$, put $c=x_i+x_j$ and replace the pair of coordinates by $(u,c-u)$ for $0\le u\le c$. As $W_{ii}=W_{jj}=W_{ij}=0$, the objective is affine in $u$. An endpoint is also a maximizer and has smaller support, a contradiction.

On $I$ the normalized weights are $W_{ij}/3=1-m_{ij}/3$ for $i\ne j$. Thus $F_W$ restricted to $I$ is precisely the objective $F$ for $H_I$. Since the maximum is preserved by restriction,~\eqref{eq:ray} gives
\[
 C(H_I)=\frac1{1-\max F_W}>\frac1{1-D}=T.
\]
Our hypothesis forces $b(H_I)\ge r$. Lemma~\ref{lem:order} and Theorem~\ref{thm:weighted} give the result.
\end{proof}

\subsection{A linear inequality}

We now compare the two optimizations in~\eqref{eq:b} and~\eqref{eq:C}. The idea is to choose a deletion set $U$ while controlling the loss in $C$. Deleting a vertex costs two units in $s$, so it suffices to limit the loss in $C$ at each step to $1-2\cdot(2/5)=1/5$. Once all degrees are at most two, we can charge the remaining edges directly.

\begin{theorem}\label{thm:linear}
Every loopless multigraph $H$ on $k$ vertices with edge multiplicities at most two satisfies
\begin{equation}\label{eq:linear}
 C(H)\le k-\frac25 s(H).
\end{equation}
\end{theorem}

\begin{lemma}\label{lem:low}
If every degree in $H$ is at most two, then $C(H)\le k-2e(H)/5$.
\end{lemma}
\begin{proof}
For every nonnegative vector $z$ we have
\[
 k-\Phi_H(z)=\sum_i(1-z_i)^2+\frac23\sum_{ij\in E(H)}z_i z_j,
\]
where the second sum counts each undirected edge once, with multiplicity. Allocate half of the square at each vertex to each incident edge. The degree assumption ensures that the total allocation at a vertex does not exceed its square. For an edge with endpoint coordinates $x,y$, its contribution together with these two allocations is
\[
 \frac{(1-x)^2+(1-y)^2}{2}+\frac23xy
 =\frac25+\frac5{12}\left(x+y-\frac65\right)^2+\frac1{12}(x-y)^2.
\]
Summing over the edges gives $k-\Phi_H(z)\ge 2e(H)/5$.
\end{proof}

\begin{lemma}\label{lem:delete}
If $H$ has a vertex of degree at least three, then there exists a vertex $v$ such that
\[
 C(H)-C(H-v)\le1/5.
\]
\end{lemma}
\begin{proof}
Take a maximizing vector $z$ in~\eqref{eq:C}. Restricting to vectors with coordinate $v$ equal to zero gives precisely the optimization for $H-v$. Thus if $z_v=0$ for any $v$, then $C(H-v)=C(H)$.

Assume henceforth that every coordinate is positive. Write $A=A_H$. Differentiating in each coordinate gives $Az=\one$. In particular, for any vector $h$ with $z+h\ge0$ coordinatewise,
\begin{equation}\label{eq:perturb}
 \Phi_H(z+h)=C(H)-h^\top Ah .
\end{equation}
Choose $v$ with $a=z_v=\min_j z_j$. At a vertex $i$ of degree at least three we have
\[
 1=z_i+\frac13\sum_jm_{ij}z_j\ge a+\frac{3a}{3}=2a .
\]
Hence $a\le1/2$. The vertex $v$ need not have degree at least three. Setting $z_v$ to zero would cost $a^2$ by~\eqref{eq:perturb}, which gives only an upper bound of $1/4$. We recover the extra amount by increasing the coordinates of its neighbours.

Let $u$ agree with $z$ on the neighbours of $v$ and be zero elsewhere, and let $e_v$ denote the unit vector at $v$. The equation at $v$ gives
\[
 (Au)_v=1-a,\qquad \one^\top u\le\sum_jm_{vj}z_j=3(1-a).
\]
Since $A$ has nonnegative entries and $0\le u\le z-ae_v$, symmetry gives
\[
 u^\top Au\le u^\top A(z-ae_v)
 =\one^\top u-a(1-a)\le(3-a)(1-a).
\]
For $\lambda\ge0$ put $h=-ae_v+\lambda u$. The vector $z+h$ is feasible and has a zero at $v$. By~\eqref{eq:perturb},
\[
 \begin{aligned}
 C(H)-C(H-v)&\le h^\top Ah\\
 &\le a^2-2a\lambda(1-a)+\lambda^2(3-a)(1-a).
 \end{aligned}
\]
The choice $\lambda=a/(3-a)$ bounds the loss by
\[
 a^2-\frac{a^2(1-a)}{3-a}=\frac{2a^2}{3-a}
 \le \frac{2(1/2)^2}{3-1/2}=\frac15 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:linear}]
While the current graph has a vertex of degree at least three, delete a vertex supplied by Lemma~\ref{lem:delete}. Let $U$ be the set of vertices deleted. Summing the losses and applying Lemma~\ref{lem:low} to the final graph yields
\[
 C(H)\le\frac{|U|}{5}+C(H-U)
 \le k-\frac25\bigl(2|U|+e(H-U)\bigr)
 \le k-\frac25s(H).
\]
The last inequality uses only the definition of the minimum in~\eqref{eq:b}.
\end{proof}

\section{The exact bound and its equality cases}\label{sec:finite}

The linear bound handles all graphs with $s(H)\ge3$. When $s(H)\le2$ we will compare $H$ with a spanning subgraph having at most two edges. To handle the three residue classes at once, define $f$ on the nonnegative integers by
\begin{equation}\label{eq:f}
 f(3t+j)=t+c_j\quad(t\ge0,\ j\in\{0,1,2\}),\qquad
 (c_0,c_1,c_2)=(0,1/5,1/2).
\end{equation}
The successive increments of $f$ are $1/5,3/10,1/2$, repeated periodically. In particular, $f$ is strictly increasing. Call an unordered pair of distinct vertices a \emph{supporting pair} if it carries at least one edge. A double edge counts as one supporting pair.

\begin{theorem}\label{thm:gap}
For every multigraph $H$ as in Theorem~\ref{thm:linear},
\[
 C(H)\le f(b(H)).
\]
Equality holds precisely when $H$ has at most one supporting pair. Otherwise
\begin{equation}\label{eq:gap}
 f(b(H))-C(H)\ge\frac{2}{35},
\end{equation}
with equality precisely for a simple path on three vertices together with any number of isolated vertices.
\end{theorem}

\begin{proof}
Write $s=s(H)$, $b=3k-s$ and $g=f(b)-C(H)$. By~\eqref{eq:f}, the difference $b/3-f(b)$ is $0$, $2/15$ or $1/6$ according to whether $b$ is congruent to $0$, $1$ or $2$ modulo three. Theorem~\ref{thm:linear} gives
\[
 g\ge f(b)-k+\frac25s
    =\frac{s}{15}-\left(\frac b3-f(b)\right).
\]
For $s\ge4$ this is at least $4/15-1/6=1/10$. For $s=3$, $b$ is divisible by three and $g\ge1/5$. Both bounds are strictly greater than $2/35$, so we may assume $s\le2$.

\smallskip
\noindent\emph{At most one supporting pair.}
The objective $\Phi_H$ separates over components, so $C$ is additive. Each isolated vertex contributes one, uniquely at coordinate one. Thus an edgeless graph has $s=0$ and $C(H)=k=f(3k)$.

Suppose there is a single supporting pair of multiplicity $a\in\{1,2\}$. Then $s=a$, since any nonempty deletion set costs at least two. For coordinates $x,y$ at the endpoints, the quadratic term is
\[
 x^2+y^2+\frac{2a}{3}xy
 =\frac{1+a/3}{2}(x+y)^2+\frac{1-a/3}{2}(x-y)^2.
\]
At fixed sum the maximum of the objective occurs at $x=y$. Maximizing $4x-2(1+a/3)x^2$ gives $x=y=1/(1+a/3)$ and
\begin{equation}\label{eq:onepair}
 C(H)=k-2+\frac{2}{1+a/3}
 =f(3k-a).
\end{equation}
The two values are $k-1/2$ for a single edge and $k-4/5$ for a double edge. A double edge also attains equality in~\eqref{eq:linear}.

\smallskip
\noindent\emph{At least two supporting pairs.}
Now both the empty set and every nonempty deletion set cost at least two. Thus $s=2$ and $f(b)=k-4/5$. Keep one edge on each of two distinct supporting pairs and remove all other edges, retaining all $k$ vertices. Call the resulting graph $J$. For $z\ge0$ each removed edge $ij$ increases the objective by $2z_i z_j/3$, so $C(H)\le C(J)$.

If the two edges are disjoint, then $C(J)=k-1$ by~\eqref{eq:onepair}. Otherwise they form a path. Fix its middle coordinate at $x\ge0$. Each leaf coordinate $y\ge0$ contributes $2(1-x/3)y-y^2$, maximized at $y=(1-x/3)_+$. It remains to maximize the contribution of the path,
\[
 2x-x^2+2(1-x/3)_+^2
 =2+\frac23x-\frac79x^2\qquad (0\le x\le3).
\]
For $x>3$ the expression on the left is negative. The unique maximum is $15/7$ at $x=3/7$, with both leaf coordinates $6/7$. Consequently $C(J)=k-3+15/7=k-6/7$. In either case
\[
 g\ge (k-4/5)-(k-6/7)=2/35.
\]
Equality requires the two edges to meet. It also requires $H=J$, since any maximizer for $H$ giving equality must maximize $\Phi_J$, whose unique maximizer has all coordinates positive. At that vector even one additional edge strictly decreases the objective. Conversely the path with isolated vertices has $s=2$ and gives equality by the calculation above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:density}]
For every $r\ge4$ put $T=f(r-1)\ge1$. If $b(H)\le r-1$, Theorem~\ref{thm:gap} and monotonicity give
\[
 C(H)\le f(b(H))\le T.
\]
Lemma~\ref{lem:transfer} now yields $\dens(r)\le1-1/f(r-1)$. For $r=3t+3$ we have $f(3t+2)=t+1/2$, so
\[
 \dens(3t+3)\le 1-\frac{1}{t+1/2}=\frac{2t-1}{2t+1}.
\]
The join in Section~\ref{sec:join} gives the reverse inequality.
\end{proof}

\subsection{The optimizing proportions}

For $r\ge4$ let $T=f(r-1)$. If $b(H)\le r-1$ and $C(H)=T$, strict monotonicity forces $b(H)=r-1$. By Theorem~\ref{thm:gap}, $H$ has at most one supporting pair. Hence $s(H)$ is $0$, $1$ or $2$ and is determined by $3k-s(H)=r-1$. This determines $H$ up to isomorphism. By~\eqref{eq:onepair} and its proof, the maximizing vector in~\eqref{eq:C} is unique. Its coordinates can be read off from the components of $H$.

\begin{itemize}
\item For $r=3t+1$ we have $s(H)=0$. All $t$ vertices are isolated, with coordinate $1$.
\item For $r=3t+2$ we have $s(H)=2$. There are $t-1$ isolated vertices with coordinate $1$ and a double edge with both coordinates equal to $3/5$.
\item For $r=3t+3$ we have $s(H)=1$. There are $t-1$ isolated vertices with coordinate $1$ and a single edge with both coordinates equal to $3/4$.
\end{itemize}

In each case the coordinates sum to $T$. Dividing by $T$ gives the maximizing probability vector in~\eqref{eq:ray}. In particular, for $r=3t+3$ we recover the proportions $3/(4t+2)$ and $4/(4t+2)$ used in Section~\ref{sec:join}. For any $H$ with $b(H)\le r-1$ and at least two supporting pairs,~\eqref{eq:gap} gives $C(H)\le T-2/35$. Thus~\eqref{eq:ray} implies
\[
 \left(1-\frac1T\right)-\max F
 \ \ge\ \frac{2/35}{T(T-2/35)}.
\]
The separation holds for the optimized weighted graph. Passing to a vector of minimal support can change the proportions of the original vertex classes, so the argument gives no classification of all nearly extremal graphs.

\section{Regularity and clique factors}\label{sec:end}

\subsection{Regularity of the exceptional pair}

The construction gives uniform control of all cross-degrees. We now show that the total cross-density alone forces regularity under the clique and independence assumptions.

For $0<\xi<1$ a pair of disjoint nonempty sets $X,Y$ is \emph{$\xi$-regular} if
\[
 |d_G(U,V)-d_G(X,Y)|\le\xi
\]
whenever $U\subseteq X$, $V\subseteq Y$, $|U|\ge\xi|X|$ and $|V|\ge\xi|Y|$. A sequence of pairs is $o(1)$-regular if it is eventually $\xi$-regular for every fixed $0<\xi<1$.

For disjoint $X,Y\subseteq V(G)$ and $U\subseteq X$, $V\subseteq Y$, write
\[
 D(U,V)=e_G(U,V)-\tfrac23|U||V|.
\]
We allow empty sets here, in which case $D(U,V)=0$.

\begin{observation}\label{obs:regular}
Suppose $G[X\cup Y]$ is $K_6$-free and put $a=\alpha_3(G[X\cup Y])$. For all $U\subseteq X$ and $V\subseteq Y$,
\[
 |D(U,V)|\le |D(X,Y)|+\tfrac23a(|X|+|Y|).
\]
In particular, if $\min\{|X|,|Y|\}\to\infty$, $a=o(\min\{|X|,|Y|\})$ and $d_G(X,Y)=2/3+o(1)$, then the pair is $o(1)$-regular.
\end{observation}
\begin{proof}
At most $a$ vertices of $U$ have more than $(2|V|+a)/3$ neighbours in $V$. Otherwise these vertices contain a triangle. Summing the three degrees into $V$ and subtracting $2|V|$ gives a lower bound greater than $a$ on the number of common neighbours. They contain a second triangle, giving a $K_6$.

Each of the exceptional vertices contributes at most $|V|/3$ to $D(U,V)$, and each other vertex contributes at most $a/3$. Thus
\[
 D(U,V)\le \tfrac13a(|U|+|V|).
\]
For the reverse bound split the complement of $U\times V$ in $X\times Y$ into two rectangles. Then
\[
 \begin{aligned}
 D(U,V)&=D(X,Y)-D(X\setminus U,Y)-D(U,Y\setminus V)\\
 &\ge D(X,Y)-\tfrac13a\bigl(|X|+2|Y|-|V|\bigr).
 \end{aligned}
\]
These two estimates imply the claimed bound. Under the asymptotic assumptions it is $o(|X||Y|)$ uniformly in $U,V$. For any fixed $\xi>0$ and $|U||V|\ge\xi^2|X||Y|$ this gives $d_G(U,V)=2/3+o(1)$ uniformly. Together with $d_G(X,Y)=2/3+o(1)$ this gives the required regularity.
\end{proof}

Observation~\ref{obs:regular} applies to the two exceptional parts in Section~\ref{sec:join}, even when their sizes differ by one. The join preserves the graph they induce.

\subsection{A consequence for clique factors}

A \emph{$K_q$-factor} is a collection of vertex-disjoint copies of $K_q$ covering all vertices. Minimum degree conditions for such factors under bounds on $\alpha_p$ were studied by Nenadov and Pehova~\cite{NP}, Chang, Han, Kim, Wang and Yang~\cite{CHKWY}, and Han, Hu, Wang and Yang~\cite{HHWY}. For fixed integers $2\le p<q$ put
\[
 D_p(q)=\max\left\{1-\frac pq,\ \frac{1}{2-\RR_p(q-1)}\right\},
 \qquad \RR_p(p)=0.
\]
Hou, Wang and Yin~\cite[Theorem~1.2]{HWY} proved that for every $\mu>0$ there are $\alpha>0$ and $n_0$ such that an $n$-vertex graph $G$ has a $K_q$-factor whenever $n\ge n_0$, $q$ divides $n$, $\alpha_p(G)\le\alpha n$ and $\delta(G)\ge(D_p(q)+\mu)n$. Theorem~\ref{thm:density} gives the following explicit specialization.

\begin{corollary}\label{cor:factor}
Fix an integer $t\ge1$ and put $q=3t+4$ and $\lambda_t=(2t+1)/(2t+3)$. For every $\mu>0$ there exist $\alpha>0$ and $n_0$ such that every $n$-vertex graph $G$ with $n\ge n_0$, $q\mid n$ and
\[
 \alpha_3(G)\le\alpha n,\qquad \delta(G)\ge(\lambda_t+\mu)n
\]
has a $K_q$-factor. Conversely, as $n$ tends to infinity through multiples of $q$, there are graphs with $\alpha_3(G)=o(n)$ and $\delta(G)\ge(\lambda_t-o(1))n$ having no $K_q$-factor.
\end{corollary}
\begin{proof}
Write $\gamma=\dens(q-1)=(2t-1)/(2t+1)$. Since
\[
 \frac{1}{2-\gamma}=\lambda_t,\qquad
 \lambda_t-\left(1-\frac3q\right)=\frac{1}{(2t+3)(3t+4)}>0 ,
\]
we have $D_3(q)=\lambda_t$, proving sufficiency by~\cite[Theorem~1.2]{HWY}.

For sharpness use the covering construction of Chang et al.~\cite{CHKWY}, as in~\cite[Section~1]{HWY}. Put $m=\lfloor\lambda_t n\rfloor$. Take the $m$-vertex $K_{q-1}$-free graph $H$ of Section~\ref{sec:join} with $\alpha_3(H)=o(m)$ and $\delta(H)\ge(\gamma-o(1))m$. Join $H$ to a clique on $n-m-1$ vertices, then add a vertex $v$ adjacent precisely to $V(H)$. No $K_q$ contains $v$. The resulting graph $G$ satisfies $\alpha_3(G)\le\alpha_3(H)+3=o(n)$ and
\[
 \delta(G)\ge\min\{m,n-m-1+(\gamma-o(1))m\}
 \ge(\lambda_t-o(1))n,
\]
where the last step uses $1-(1-\gamma)\lambda_t=\lambda_t$.
\end{proof}

For instance, Corollary~\ref{cor:factor} gives the coefficients $3/5$ and $5/7$ for $K_7$-factors and $K_{10}$-factors, respectively.

\section*{Disclosure of AI assistance}
OpenAI Codex was used in developing and simplifying the mathematical arguments, checking calculations, searching the literature, and drafting and typesetting the manuscript.

\end{document}